\documentclass[11pt,reqno]{amsart}
\usepackage{lmodern}
\usepackage[margin=1.13in,headheight=14pt,headsep=18pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,microtype}
\usepackage[hidelinks,pdfauthor={Jack Ryan},pdftitle={Sharp Low-Genus Geometry at Seven Inputs, Effective Büchi Problems, and Diagonal Equations over Subrings of Number Fields}]{hyperref}
\newtheoremstyle{status}{7pt}{7pt}{\itshape}{}{\bfseries}{.}{.5em}%
{\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont\small[#3]}}
\theoremstyle{status}
\newtheorem*{mainthm}{Theorem A}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}{Proposition}[section]
\newtheorem{cor}{Corollary}[section]
\newtheorem{ringprop}[theorem]{Proposition}
\newtheorem{ringlemma}[theorem]{Lemma}
\newtheorem{ringtheorem}[lemma]{Theorem}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\F}{\mathbb F}
\newcommand{\HH}{\mathbb H}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Comm}{\operatorname{Comm}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Hten}{\mathrm{H10}}
\newcommand{\ev}{\textup{[EV]}}
\newcommand{\jr}{\textup{[JR]}}
\newcommand{\egh}{\textup{[EGH]}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\preprint}[2]{\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/#1/paper.pdf}{#2}}
\allowdisplaybreaks[2]
\title[Seven inputs, B\"uchi problems and diagonal equations]{Sharp Low-Genus Geometry at Seven Inputs, Effective B\"uchi Problems, and Diagonal Equations over Subrings of Number Fields}
\author{Jack Ryan}
\email{therealjackryan14@gmail.com}
\thanks{ORCID \href{https://orcid.org/0009-0004-6846-7480}{0009-0004-6846-7480}.}
\date{}
\begin{document}
\begin{abstract}
We prove unconditionally that the only integral curves of geometric genus at most one on the consecutive B\"uchi surface $X_7$ in characteristic zero are its 128 sign lines. Elliptic counterexamples occur at six consecutive inputs and at a particular set of seven rational inputs. The proof determines the commensurator of a sphere with eight cone points by certified interval arithmetic and an exact lattice calculation. A separate K3 argument gives infinitely many rational exceptions at any five rational inputs.

Assuming the effective Vojta inequality of OpenAI, we compute consecutive B\"uchi bounds in bounded degree for every exponent. Over a fixed number field, seven consecutive square tests and one further computable integer test recognize monic square quadratics. Over all fields of degree at most $d$, the optimal number of rational square tests has order $\log(d+1)$. The higher-power analogue uses in addition the Artinian Eisenbud--Green--Harris assertion of OpenAI.

Assuming the effective Vojta inequality and the integer definition of Jaswal and Ryan, one fixed diagonal quadratic system with one varying right side is undecidable simultaneously over all unital subrings of a given number field. We obtain undecidability even for systems of the single relation $A^2+B^2-C^2-D^2=2$ with at most three occurrences of each variable. An unconditional cyclic cubic example separates this conclusion from direct translation of arbitrary systems over the same ring.
\end{abstract}
\maketitle

\section{Introduction}
A sequence of squares with second differences two has the form
$x_i^2=i^2+bi+c$. B\"uchi's question asks whether a sufficiently long
integer sequence must satisfy $x_i^2=(i+u)^2$. Three questions about
the polynomial $f(T)=T^2+bT+c$ arise naturally. Which curves can
parametrize exceptions? How many evaluations leave only finitely many
exceptions? How many exclude them all? The distinction between the last
two questions matters even for consecutive inputs.

\subsection{Unconditional geometry}
For $m$ distinct finite arguments $a_i$ let $X_m\subset\PP^m$ be the
surface on which
\[
 x_i^2=w^2a_i^2+ba_i+c\quad(0\le i<m)
\]
for some $b,c$. Its sign lines are
\begin{equation}\label{lines}
 [w:x_0:\cdots:x_{m-1}]
 =[v:\epsilon_0(u+a_0v):\cdots:\epsilon_{m-1}(u+a_{m-1}v)],
 \qquad \epsilon_i=\pm1.
\end{equation}
The consecutive surface has $a_i=i$, so its equations are
$x_{i+2}^2-2x_{i+1}^2+x_i^2=2w^2$ for $0\le i\le m-3$.
\begin{mainthm}[Unconditional]
Over an algebraically closed field of characteristic zero, every integral
curve of geometric genus at most one on the consecutive $X_7$ is one of
the $2^7$ lines \eqref{lines}. This holds for every nonconstant seven-term
arithmetic progression, and the length is sharp.
\end{mainthm}

At seven inputs the genus estimate allows equality. Equality
would give a covering of a hyperbolic orbifold and an involution of
the covering surface. We show that the involution must descend, then
use the positions of its fixed points. The computational part certifies
one hyperbolic length with sufficient precision to exclude arithmeticity.
Neither the geometry nor the lower bounds of Section~\ref{tests} require
a Diophantine conjecture.

\subsection{Conditional arithmetic and undecidability}
Throughout, \ev\ denotes the effective inequality in Theorem~A of
\cite{EV}, dated 11 December 2026, or its three-point Corollary~1.1
where specified. We take these assertions as hypotheses.
The further hypotheses \jr\ and \egh\ are respectively Theorem~A
of \cite{JR} and Corollary~1.2 of \cite{EGH}. These manuscript inputs
are stated at their places of use. In particular the logical applications
assume the integer definition itself, including whatever is needed for
its proof. No verification of the three manuscripts is claimed here.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Conclusion & Inputs beyond classical results\\
\midrule
Theorem A, rational lower bounds, order obstructions & None\\
Effective consecutive bounds and logarithmic square tests & \ev\\
Eight chosen square tests over a fixed field & Theorem A and \ev\\
Logarithmic tests for every fixed exponent & \ev\ and \egh\\
Undecidability over every unital subring & \ev\ and \jr\\
\bottomrule
\end{tabular}
\end{center}

For $k\ge2$ a test set recognizes translated powers if every monic
degree-$k$ polynomial taking $k$th-power values there is $(T+u)^k$.
Write $s_k(d)$ for the least size of a rational test set working in
every number field of degree at most $d$. We obtain
\[
 6+\floor{\log_2 d}\le s_2(d)
 \le\min\{4d+5,\ 32(1+\floor{\log_2 d})+5\}.
\]
The lower bound is unconditional. The upper bound under \ev\ concerns
the number of tests, with no corresponding bound on their largest
argument. The proof relates the discriminant of a point to the degree
needed to interpolate its conjugates. Low-degree curves are the
potential obstruction to interpolation. Their genera rule them out.

For each number field $K$ we give, under \ev\ and \jr, one integer
matrix and a right side depending on an integer $N$ in one entry only.
For every $\Z\subseteq R\subseteq K$, solvability in squares from $R$
encodes the same undecidable set of $N$. We also treat systems using
only the relation $A^2+B^2-C^2-D^2=2$. The proof for this restricted
language distinguishes undecidability from preservation of individual
systems upon passing between rings.

\subsection{Context}
For the original logical motivation see Lipshitz \cite{Lip} and Mazur
\cite{Maz}. Vojta \cite{Voj} treated the consecutive surfaces at
$m\ge8$ and the implication from non-density. Yamagishi \cite{Yam}
considered number fields and inputs with periodic first differences.
Pheidas and Vidaux \cite[p.~350]{PV} discuss explicitly the distinction
between finiteness at eight and rigidity at a longer length. See also
the survey \cite{PPV}. Pasten \cite[Theorems 2.7 and 7.9]{Pas}
established the arbitrary-input geometry at eight and the corresponding
conditional finiteness. His work on powerful values \cite{Pow}
introduced the marked-line method used here. Garc\'ia-Fritz \cite{GF}
studied the variable leading coefficient. Our argument counts the cost
of ramification and of short contacts together, then uses the field of
the projective tuple of power roots to control the discriminant.

\subsection*{Acknowledgements}
AI tools were used extensively in developing the arguments, writing
and checking the computational certificates, searching the literature,
and drafting and revising the manuscript. The author takes responsibility
for the contents of the paper.

\section{Sharp low-genus geometry on the consecutive surface}\label{geom}
\subsection{The evaluation plane}
The squared coordinates, including $w^2$, are the evaluations of a
binary quadratic $G$ at $q=m+1$ marks on $\PP^1$, one of them $\infty$.
Changing the projective coordinate rescales the lifts of the marks and
induces a diagonal change on the surface. The inverse image of the plane
of evaluations under coordinatewise squaring is a complete intersection
of $m-2$ quadrics, since squaring is finite flat (use squarefree
monomials on each chart). Any three evaluations are independent.
Consequently any $m-2$ columns of a matrix of independent linear
relations are independent, by complementary minors. At most two
coordinates vanish at a point. Multiplying the columns by the
coordinates therefore gives a Jacobian of full rank. Connectedness of
positive-dimensional projective complete intersections and smoothness
give geometric integrality. Adjunction yields
$\omega_{X_m}\simeq\OO_{X_m}(m-5)$. In particular $X_5$ is a K3
surface. The inverse image of the conic of square forms is precisely
\eqref{lines}, including its points at $w=0$. Comparing two distinct
evaluations shows that the displayed sign vectors give distinct lines.

\subsection{The equality case}
We may work over $\C$ by descending the curve, its normalization and
the maps to a finitely generated field and embedding it into $\C$.
Let $C$ be the smooth model of an integral curve outside the sign lines.
The generic quadratic has two distinct roots. At least one varies,
since the map to the evaluation plane is finite. Order the roots
$\alpha,\beta$ on the normalization $C'$ in the field of a root over
$\C(C)$. Write $l=\deg(C'/C)\in\{1,2\}$ and choose
$H=\deg\alpha\ge\deg\beta$. If $l=2$, the covering involution $\tau$
interchanges the roots and both degrees equal $H$.

At $w\in C'$ let $t_w$ be the contact order of $\alpha$ with the
marked divisor, $J_w$ the intersection order of $(\alpha,\beta)$ with
the diagonal, and $e_w$ the ramification index over $C$. Put
$N=\#\{w:t_w>0\}$. Then
\[
 \sum t_w=qH,\qquad \sum J_w=H+\deg\beta,\qquad
 l(2g(C)-2)+\sum(e_w-1)=2g(C')-2\ge(q-2)H-N.
\]
The middle identity uses the diagonal class $(1,1)$, and the last
inequality counts only ramification above the marks.

If $l=1$, we have $\ind_{t_w>0}\le t_w/2+J_w/2$.
This is immediate for $t_w=0$ or $t_w\ge2$.
For $t_w=1$ it holds when $J_w\ge1$, including when $\beta$ is
identically the mark. Otherwise send that mark to zero and a mark
avoiding both specializations to infinity. The ratio of the two
evaluations then has valuation $v_w(\alpha\beta)=1$, impossible for
a square. Thus $2g(C)-2\ge(q/2-3)H$. This includes curves with an
identically zero coordinate.

If $l=2$, then
\begin{equation}\label{localgeom}
 e_w-1+\ind_{t_w>0}\le t_w/2+J_w .
\end{equation}
At a ramification point the two roots coincide. If also marked, their
orders at the mark agree. The same evaluation ratio is a square
downstairs, so $4\mid 2t_w$ and $J_w\ge t_w\ge2$, giving strict
inequality. At an unramified marked point a coincidence again gives
strict inequality, and without a coincidence $t_w$ is even by parity.
At unmarked points the assertion follows from $J_w\ge e_w-1$.
Summation gives $2(2g(C)-2)\ge(q/2-4)H$.

Now $q=8$. Genus at most one forces $l=2$, genus one, and equality
throughout. In particular $\alpha$ has index exactly two everywhere
above the marks and is unramified elsewhere. Every coincidence of
$\alpha$ and $\beta$ lies away from the marks.

\subsection{A commensurator}
Normalize the marks to $D=\{-3,-2,-1,0,1,2,3,\infty\}$.
Let $\Gamma<\mathrm{PSL}_2(\R)$ uniformize the sphere with order two
at each point of $D$. Its orbifold Euler characteristic is $-2$.
The involution $z\mapsto-z$ gives an index-two overgroup $\Delta$.
In the coordinate $z^2$ its quotient has orders four at $0,\infty$
and two at $1,4,9$. We shall prove
\begin{equation}\label{comm}
 \Comm^+(\Gamma)=\Delta,
\end{equation}
where the left side consists of orientation-preserving isometries
conjugating $\Gamma$ to a commensurable group.

Indeed, the ramification just proved makes $\alpha$ an orbifold
covering, so $C'=\HH/\Lambda$ for a torsion-free finite-index
$\Lambda<\Gamma$. A lift of $\tau$ normalizes $\Lambda$ and hence
commensurates $\Gamma$, even if $\Lambda$ is not normal in $\Gamma$.
By \eqref{comm} the lift normalizes $\Gamma$, as $[\Delta:\Gamma]=2$.
Thus $\beta=\alpha\circ\tau$ equals $\alpha$ or $-\alpha$. The first
contradicts distinctness, the second gives a coincidence at each
preimage of zero. This proves Theorem A once \eqref{comm} is established.

\subsection{Discrete overgroups}
We prove below that $\Gamma$ is nonarithmetic. The commensurator
theorem of Margulis \cite[Ch.~IX, \S1, Theorem 1(B), p.~298]{Mar}
then gives discreteness. See also Borel \cite{Bor} and
Maclachlan--Reid \cite[Theorem 10.3.5]{MR}. Since $\Delta$ already
commensurates $\Gamma$, it suffices to exclude proper discrete
overgroups of $\Delta$.

Such an overgroup has finite index $n=[G:\Delta]\ge2$ by area,
and its quotient is a compact sphere by Riemann--Hurwitz. If its
cone orders are $r_1\le\cdots\le r_s$, the area in units of $2\pi$
and the local degrees give
\begin{equation}\label{fibres}
 s-2-\sum_j1/r_j=1/n,\qquad
 n=r_j(a_j/2+b_j/4+c_j),\quad \sum a_j=3,\quad\sum b_j=2 .
\end{equation}
Here $a_j,b_j,c_j$ count source points of orders $2,4,1$ respectively.
Each occurring source order divides $r_j$. Some $r_j$ is divisible
by four, so $1/n\ge s/2-7/4$ and $s=3$ or $4$. For four cones
$n\le4$. For three, the largest reciprocal sum below one is $41/42$
(attained at $2,3,7$), so $n\le42$. For each $n$ enumerate ordered
tuples with $2\le r_j\le4n$, distribute the three and two source
cones, and retain nonnegative integral $c_j$. The triangle list is
\[
\begin{array}{c|l@{\qquad}c|l}
 n & (r_1,r_2,r_3)&n&(r_1,r_2,r_3)\\ \hline
3 &(2,12,12),(4,4,6)&8&(2,4,8)\\
4 &(2,8,8),(4,4,4)&12&(2,3,12),(2,4,6),(3,3,4)\\
5 &(2,4,20)&20&(2,4,5)\\
6 &(2,4,12),(3,4,4)&24&(2,3,8)
\end{array}
\]
Four cones give only $(2,2,4,4)$ at index two and $(2,2,2,4)$ at
index four. Index two requires a nonidentity M\"obius map preserving
$\{0,\infty\}$ and $\{1,4,9\}$ separately. A scaling is trivial and
an inversion $x\mapsto c/x$ would require $c=9$ but $9/4\ne4$.
There is no three-cone signature at $n=2$ either. At index four
\eqref{fibres} gives two double and two single transpositions. In
$S_4/V_4$ the two single transpositions have the same image by the
product relation. Thus the monodromy preserves a partition into two
pairs, giving an intermediate index-two overgroup, already excluded.

All triangles listed except $(2,4,20)$ are arithmetic by
\cite[Theorem 3, pp.~105--106]{Tri}. A finite-index inclusion would
make $\Gamma$ arithmetic too. For $(2,4,20)$ the order-20 fibre
consists of one order-four point of local degree five. Use $x=z^2$
or $1/z^2$ to place it at infinity. The other order-four point is
zero, and the remaining marks are distinct positive rationals.
Putting the target orders 20 and 4 at infinity and zero gives a monic
polynomial after scaling. There are two possible zero fibres.

For $P=x(x-u)^2(x-v)^2$ the points $u,v$ are distinct positive
rational marks. The two other critical points are distinct roots of
$5x^2-3(u+v)x+uv$ and must have equal image. Yet the linear
coefficient of the remainder of $P$ modulo this quadratic is
\[
 \frac4{625}(u^2-3uv+v^2)(9u^2-2uv+9v^2)\ne0.
\]
For $P=x(x-u)^4$ the order-two fibre contains $u/5$ twice and the
three positive rational marks. Their sum is $18u/5$, so $u>0$ is
real. But $P'=(x-u)^3(5x-u)$ shows that $P(u/5)$ is attained at
only one further real point. This excludes the last triangle.

\subsection{An arithmetic test for one length}
Cut the orbifold along its real circle. We construct the resulting
right-angled octagon below. In particular $\Gamma$ is the index-two
orientation-preserving subgroup of a hyperbolic reflection group in
dimension two. Let $\ell$ be the side length between the vertices
over 2 and 3. The product $\gamma$ of their half-turns translates by
$2\ell$. Put $X=\tr^2\gamma=4\cosh^2\ell$.
If $\Gamma$ were arithmetic, $u=\tr(\gamma^2)=X-2$ would be an
algebraic integer in its totally real invariant trace field. At every
other real place norm-one Hamilton quaternions have trace in $[-2,2]$,
by Takeuchi's characterization \cite[Theorem 1 and \S3.1]{Tak}.
Linowitz \cite{Lin} bounds the field degree for genus-zero arithmetic
Fuchsian groups by seven.

We certify
\begin{equation}\label{trace}
\begin{gathered}
 T<10^{58}X<T+1,\\
 T=148771189871076076738234830290251504784709114060017548884251 .
\end{gathered}
\end{equation}
Set
$x=T10^{-58}-2$, $B=10^{45}$. A minimal polynomial for $u$ of
degree at most seven would have coefficient $1$-norm at most
$14\cdot3^6=10206$, by factoring and using $0<u<13$.
Use its coefficients, padded by zeros, on the columns of the matrix
\[
 M_j=(e_j,\floor{Bx^j})^{\mathsf t}\in\Z^9,\qquad 0\le j\le7,
\]
where $e_j$ lists the eight standard coordinates. By the mean value
theorem the last coordinate has magnitude at most
$10206(1+B\cdot7\cdot13^6\,10^{-58})<10207$. The resulting nonzero
vector has squared norm below $10^9$.

In contrast, for the integral change of basis $U$ returned by lattice
reduction the certificate checks $|\det U|=1$ and, writing $D_i$
for the leading principal minors of $(MU)^{\mathsf t}MU$, verifies
\[
 D_0=1,\qquad \min_{1\le i\le8}D_i/D_{i-1}>10^{13}.
\]
These are exact rational computations. Projection orthogonal to the
columns preceding the last column used in a nonzero combination gives
this lower bound for its squared length. No quality guarantee for
lattice reduction is needed. The second certificate uses 110 decimal
places, degree bounds $8\le h\le13$, $B=10^{6h+17}$ and coefficient
bound $14\cdot3^{h-1}$ in the same calculation. Thus even the earlier
degree bound eleven of Maclachlan \cite{Mac} suffices.

\subsection{Constructing the octagon}
Consider $y''+Qy=0$ with
\[
 Q(z)=\sum_{j=-3}^3\left(\frac{s}{(z-j)^2}+\frac{k_j}{z-j}\right),
 \qquad s=3/16,\quad k_{-j}=-k_j.
\]
Set $k_0=0$, $k_1=a$, $k_2=b$ and $k_3=(-9/16-a-2b)/3$ for real $a,b$. The ratio of independent solutions is meromorphic
and locally univalent on $\HH$ by the constant Wronskian. The exponents
are $1/4,3/4$ at every mark, including infinity since
$Q(z)=s/z^2+O(z^{-4})$. Thus in a suitable chart the ratio is a
square root times a holomorphic unit. Under a M\"obius substitution
$z=z(t)$ the new solutions are $y(z(t))/\sqrt{z'(t)}$, with potential
$Q(z(t))z'(t)^2$.

For the successive edges $h=0,1,2,3$ use $0<t<1$ and
$z=h+t$ for $h<3$, then $z=3+5t/(2(1-t))$.
On the last edge a finite pole $i$ moves to $v=(i-3)/(i-1/2)$
with simple coefficient $5k_i/(2(1-v)^2)+2s/(1-v)$.
The old infinity moves to 1 with coefficient $2s/5$.
These principal parts determine the potential since the new infinity
is ordinary.

Take the left Frobenius solutions $U,V$ with leading terms
$t^{1/4},\sqrt2\,t^{3/4}$, and the right solutions
$\widetilde U,\widetilde V$ with the same normalization in $1-t$.
At $1/2$ divide both fundamental matrices by $2^{-1/4}$. Their
determinants become $1,-1$ in increasing $t$. Write
\[
 \begin{pmatrix}\widetilde U&\widetilde V\\
 \widetilde U'&\widetilde V'\end{pmatrix}
 =\begin{pmatrix}U&V\\ U'&V'\end{pmatrix}
 \begin{pmatrix}A&C\\ B&D\end{pmatrix},\qquad
 \widetilde w=\frac{C+Dw}{A+Bw},\quad w=V/U .
\]
Throughout the parameter box below we certify $A,C>0>B,D$.
The zero $w_*=-C/D$ and pole $-A/B$ satisfy $0<w_*<-A/B$ by
$AD-BC=-1$. The map sends the disk of squared radius
$L=AC/(BD)$ onto that of squared radius $R=CD/(AB)$, both centered
at zero, as is seen on the boundary circles. The normalized series
are positive on the respective half-intervals. The Wronskians give
strict monotonicity, and $A+Bw,C+Dw$ are positive at the midpoint.
For the inverse map the denominator satisfies
\[
 -D+B\widetilde w(1/2)=(A+Bw(1/2))^{-1}>0 .
\]
It stays positive as $\widetilde w$ decreases to zero. Thus the entire
side traverses $[0,w_*]$ once, with
\[
 \cosh(\text{length})=(1+w_*^2/L)/(1-w_*^2/L)=1-2BC .
\]

With edge subscripts, seek a zero of
$f=R_0-L_1,\ g=R_1-L_2$. On opposite faces of the square of radius
$10^{-64}$ about the following rational centre (digits continued on
the second line of each entry), the corresponding component points
strictly inward.
\[
\begin{aligned}
 a_0&=-0.01169667779265837801177180285618499522\\[-2pt]
 &\phantom{=-0.}90175456325892161941755456649394087969\\
 b_0&=-0.04195949753925015864297328051004898249\\[-2pt]
 &\phantom{=-0.}58616244089310722382932909030105128969 .
\end{aligned}
\]
The interval verification below proves this assertion. To see the
Poincar\'e--Miranda step directly, Brouwer's theorem applied to the coordinatewise projection of
$(a,b)+(f,g)$ onto the square gives an interior zero.

At that zero the first three edges lie in a common hyperbolic disk.
Continuation in the upper half-plane multiplies the positive local
square root by $i$ on the negative ray. Uniqueness of the normalized
series therefore identifies the right chart of an edge with $i$
times the next left chart, with an additional factor $\sqrt{5/2}$
at 3 from the last substitution. In particular the angles are right.
The last edge is radial in the right chart at 3, and
$(5/2)(-C_3/D_3)^2<R_2$ keeps it inside the disk.

Evenness and reality give $w_0(-\bar z)=i\overline{w_0(z)}$ first
near zero, then throughout $\HH$. This supplies the other four sides.
The exponents at infinity give a common limit
$v_4=\lim_{y\to+\infty}w_0(iy)=i\overline{v_4}$, so the two sides
close on the symmetry axis. Divide by $\sqrt{L_0}$ and pass to Klein
coordinates $w\mapsto 2w/(1+|w|^2)$. Geodesics become chords. To
compute vertex $j$, start with zero in its local chart and undo the
preceding changes in reverse order. A change sends a next coordinate
$w$ to $(C+iAw)/(-D-iBw)$, with the extra scale at 3 applied to the
last edge coordinate before undoing edge 2. Reflect the three middle
vertices across $y=x$. For each oriented chord and every other vertex
the determinant of the chord and the displacement to that vertex is
greater than $1/100$. This proves strict convexity and positive
orientation.

To check the interior, precompose $w_0$ with a M\"obius map of the
unit disk onto $\HH$, obtaining $F$. The boundary expansions exclude
accumulation of poles there. All $P$ interior poles are simple and
$F'$ has no zeros, so the turning number of $F(re^{i\theta})$ for
$r$ near one is $1-2P$. On closed side arcs the tangents converge
smoothly. At a corner rotated to 1 the derivative has a factor
$(1-\zeta)^{-1/2}$ times a unit in $\sqrt{1-\zeta}$. As $r$ tends
to one and then the arc shrinks, the argument of $1-re^{i\theta}$
changes by $-\pi$, giving exactly the positive exterior turn $\pi/2$.
The limiting total turn is that of the simple polygon, $2\pi$.
Hence $P=0$. The argument principle for $F-c$ now gives one preimage
inside the polygon and none outside, for values $c$ off the boundary.
Openness excludes interior preimages of the boundary. Reflection in
the sides and doubling identify the quotient with the prescribed
marked sphere, with cone angles $\pi$. In particular
$X=4(1-2B_2C_2)^2$.

\subsection{Certified errors}
In either endpoint coordinate let $(v,k_v)$ denote the pole positions
and residues. Write $t^2Q(t)=s+\sum_{j\ge1}c_j(2t)^j$ in that
coordinate. Then
\[
 c_1=k_0/2,\qquad
 c_j=\sum_{v\ne0}\frac{s(j-1)/v-k_v}{2(2v)^{j-1}}\quad(j\ge2).
\]
After removal of the leading term, the series for each solution is
$\sum w_n(2t)^n$ with $w_0=1$ and
\[
 w_n=-\frac{2}{n(2n+\sigma)}\sum_{j=1}^n c_j w_{n-j},
 \qquad \sigma=-1,\,+1
\]
respectively. The scaled midpoint entries are $\sum w_n$ and
$\pm\sum(4n+2+\sigma)w_n/2$, with minus for the right derivative.
Set $r=1/2$ on the first three edges and $3/4$ on the last.
The checks $|v|\ge1/(2r)$ for $v\ne0$ and $|k_v|<1/3$ give
$|c_j|\le4jr^j$ by summing at most seven terms.
With $\rho=6r/5$ the program checks $|w_n|\le\rho^n$ through 11.
Induction continues since for $n\ge12$
\[
 \frac{4\sum_{j\ge1}j(5/6)^j}{n(n-1/2)}
 =\frac{120}{n(n-1/2)}<1 .
\]
Summing the geometric tail with the derivative weights bounds both
errors after $N$ by $10(2N+22)\rho^{N+1}$. For $N=400$ this is below
$10^{-80}$ on the first three edges and $10^{-14}$ on the last.
The sum of absolute nonconstant terms including this error is below
$1/4$ on each half-interval, giving the positivity used above.

All endpoints are integer multiples of $10^{-100}$, rounded outward
at each operation using floor, negated floor and integer square root.
Bisect each face in its free coordinate. The signed inward components
exceed 14 and 92 times the box radius respectively. On the entire
box the same operations check the signs, disk containment, convexity
and \eqref{trace}. The higher precision run uses $N=640$, mesh
$10^{-170}$, radius $10^{-125}$ and tail allowances $10^{-135}$
and $10^{-25}$, with its rational centre specified in the certificate.
This proves nonarithmeticity, hence \eqref{comm}, and completes the
proof of Theorem A.

\subsection{Why the inputs matter}
At $0,\ldots,5$ identify coordinates in pairs equidistant from $5/2$.
The resulting curve in $\PP^3$ is
$z_2^2-z_1^2=2w^2,\ z_3^2-z_1^2=6w^2$.
For eight projective marks $\{\pm1,\pm2,\pm3,\pm4\}$ identify the
two coordinates of each pair. The equations become $z_i^2=ai^2+b$
for $1\le i\le4$, again two independent quadrics after elimination.
Both intersections are smooth by the complementary-minor test, hence
have genus one by adjunction. Their generic quadratics have distinct
roots. Moving one paired mark to infinity gives seven finite inputs.
At six consecutive inputs the genus estimate allows slack. For the
paired example equality is possible because the fixed points of
$z\mapsto-z$ lie outside the marks.

\section{Effective B\"uchi problems and the marked line}\label{arithmetic}
\subsection{The arithmetic input}
Use absolute logarithmic heights with sup norms. For a number field
$F$ put $\delta_F=\log|\Disc F|/[F:\Q]$ and
$\lambda_w=\log\#\kappa(w)/[F:\Q]$ at a finite place $w$. Normalize
$v_w$ to have value one on a uniformizer. The count $N^{(1)}_{F,S}$
sums $\lambda_w$ once per contact outside the places above $S$.

We assume the following instance of \cite[Theorem A]{EV}. Given a
smooth projective integral variety over a number field $B$, a reduced
normal crossings divisor $D$ (possibly empty), a big bundle $A$,
models, finite exclusions including infinity, height presentations,
a degree bound $r$ and rational $\epsilon>0$, one can compute a proper
closed subset $Z\supseteq D$ and a constant $C$ such that, off $Z$,
\begin{equation}\label{evineq}
 h_{K_X+D}(P)\le\delta_F+N^{(1)}_{F,S}(D,P)+\epsilon h_A(P)+C,
 \quad F=B(P),\quad [F:B]\le r .
\end{equation}
In positive dimension one may prescribe any integer $C$ and allow
$Z$ to change. All effectivity assertions mean terminating algorithms,
with no claim of practical running time.

\begin{lemma}[Unconditional]\label{disc}
Let $Y$ be a projective point, $B=\Q(Y)$ its field of coordinate
ratios, $u=[B:\Q]$, and $Z$ its set of conjugates. If homogeneous
forms of degree $D$ interpolate arbitrary values on $Z$ in a fixed
affine normalization, then
\[
 \delta_B\le 2D h(Y)+\log u .
\]
One may always take $D=u-1$.
\end{lemma}
\begin{proof}
Normalize one coordinate to 1 and let $\mathfrak a$ be the fractional
ideal generated by the coordinates. Choose $u$ degree-$D$ monomials
with nonsingular embedding matrix. Their values span a full lattice
inside $\mathfrak a^D$, so the squared absolute determinant is at least
$|\Disc B|\,\mathrm N(\mathfrak a)^{2D}$. Hadamard bounds it above by
$u^u\prod_\sigma\|\sigma Y\|_\infty^{2D}$. The finite contribution to
$uh(Y)$ is $-\log\mathrm N(\mathfrak a)$, giving the assertion.
Products of linear forms separately excluding the other $u-1$ points
give the last claim.
\end{proof}

\subsection{Non-density alone}
\begin{prop}[Unconditional]\label{grid}
Let $m\ge3$. Suppose a nonzero polynomial $P(b,c)$ of total degree $E$ vanishes
whenever $i^2+bi+c$ is a square for $0\le i<m$ in a field of
characteristic zero. Then $m(2E+1)$ consecutive tests force a monic
quadratic to be a square. A common relation works for a collection of
fields.
\end{prop}
\begin{proof}
For a polynomial $f$ passing the longer test, $a^{-2}f(aT+j)$ passes
the shorter one for $1\le a\le2E+1$, $0\le j\le2E$. The largest index
is $m(2E+1)-1$. Hence
\[
 a^{2E}P\big((2j+b)/a,(j^2+bj+c)/a^2\big)
\]
vanishes on the grid. Its degree in each variable is at most $2E$,
so it vanishes identically. If $b^2-4c\ne0$, then over the algebraic
closure one can prescribe any nonzero discriminant $(b^2-4c)/a^2$
and then any linear coefficient by choosing $j$. This would make $P$
zero on a dense open set.
\end{proof}

\begin{cor}[Conditional on EV]\label{simple}
For $[K:\Q]\le d$ one can compute a sufficient length
$M_2(d)=(2d+4)(2E(d)+1)$ from a coefficient relation of degree $E(d)$.
\end{cor}
\begin{proof}
Take $m=2d+4$. In \eqref{evineq} on $X_m/\Q$ use $D=\varnothing$,
$r=d$, $A=\OO(1)$ and $\epsilon=1/2$. Present the canonical bundle
via the adjunction isomorphism with $\OO(m-5)$ and all monomials
of that degree, giving exactly $(2d-1)h$. By Lemma~\ref{disc},
$\delta_{\Q(P)}\le2(d-1)h(P)+\log d$. With $C<-\log d$ the computed
closed set contains every such point. On $w=1$ multiply a defining
form of degree $u$ nonzero on the surface by all its sign transforms,
taking each of the $2^m$ transforms once. The product is nonzero by
integrality and is a polynomial in the squares. Substitution of
$i^2+bi+c$ gives a nonzero relation of degree at most $2^{m-1}u$.
Apply Proposition~\ref{grid}.
\end{proof}
Over one fixed $K$, non-density of $X_6(K)$ alone gives such a
relation by finite projection. Under \ev\ it is computable by taking
$r=1$ and $C<-\delta_K$. No point on a discarded curve has to be
bounded for this argument.

\subsection{Effective finiteness}
Let $k\ge2$, $n\ge1$, $q>n$, $q\ge3$. Choose distinct marks
$A_i$ on $\PP^1$ with fixed rational lifts, or lifts over $K$ in
the fixed-field case. For a nonzero binary form $G$ of degree $n$
consider
\begin{equation}\label{eval}
 [G(A_1):\cdots:G(A_q)]=[y_1^k:\cdots:y_q^k],
 \qquad Y=[y_1:\cdots:y_q]\in\PP^{q-1}(K).
\end{equation}
For $n\ne k$ the lifts matter. Denote the distinct roots by $\alpha_i$,
their multiplicities by $m_i$, and assume all $m_i<k$. In degree $k$
this excludes precisely the scalar multiples of powers of linear forms.
Write $p$ for the least prime divisor of $k$ and put
\[
 \Psi_k(d)=\max\left\{1+\frac d{k-1},\
                  \frac pk+\frac{pd}{k(p-1)}\right\},\qquad
 m_k(d)=\floor{2k\Psi_k(d)} .
\]
In numerical coefficients use $d=1$ for a fixed field, regardless of
its degree.

\begin{theorem}[Conditional on EV]\label{marked}
If $q>2n\Psi_k(d)$, the projective forms \eqref{eval} are effectively
finite over one fixed field or, for rational marks, in the union over
all fields of degree at most $d$. For a specified type with $s$ distinct
roots and a maximum-height root of multiplicity $m$, it also suffices
that
\[
 q(1-1/L_m)>2s+2(d-1)n/k,\qquad L_m=k/\gcd(k,m).
\]
Both conclusions require only \cite[Corollary 1.1]{EV}.
\end{theorem}

\subsubsection*{Heights and fields}
In the varying case take $B=\Q(Y)$, in the fixed case $B=K$.
Evaluation is injective since $q>n$, so $[G]$ is defined over $B$.
Put $h_i=h(\alpha_i)$ and $H=\max h_i$. Evaluating the product of the
linear factors place by place gives
\begin{equation}\label{ht}
 kh(Y)\le\sum m_i h_i+O(1),\qquad
 \delta_B\le 2(d-1)h(Y)+O(1)
\end{equation}
by Lemma~\ref{disc}. All constants here and below are effective.
For the first one, primitive rational lifts of size at most $T$ allow
$n\log(2T)$, and general lifts use the local sup norms with the factor
two only at infinity. For fixed $K$ the second constant is $\delta_K$.

For distinct projective points $u,v$ define
$I_w(u,v)=v_w(\det(u,v))-\min_jv_w(u_j)-\min_jv_w(v_j)$.
The product formula and the archimedean determinant bound give
\begin{equation}\label{contact}
 \sum_{w\nmid\infty}\lambda_w I_w(u,v)\le h(u)+h(v)+\log2 .
\end{equation}
This includes poles, and the sum is unchanged by field extension.
Let $S$ exclude infinity, residue characteristics at most $n$, bad
reduction of the lifts or marks, and any model exclusions. Write
$D=\sum A_i$. For a root $\alpha$ outside the marks, $E=B(\alpha)$,
we will use
\begin{equation}\label{line}
 (q-2-\epsilon)h(\alpha)\le\delta_E+N^{(1)}_{E,S}(D,\alpha)+O(1).
\end{equation}
Indeed \eqref{evineq} on the line, with the degree-$(q-2)$ monomials
presenting $K_{\PP^1}+D$, gives this outside an effective finite set,
absorbed in the constant. Use relative degree $n$ over $K$ or absolute
degree $dn$ over $\Q$. Enlarging the counting field decreases the
count by $\sum(e_{w/v}-1)\lambda_w$ over counted places upstairs,
at most the increase in the normalized discriminant by the different.

\subsubsection*{One local calculation}
Fix $\alpha=\alpha_i$, $m=m_i$ and a place $w$ of $E$ above $v$ of
$B$ outside $S$. Extend its valuation to a splitting field on the
same scale. Put $t_w=\sum_j I_w(\alpha,A_j)$,
$J_w=\sum_{j\ne i}I_w(\alpha,\alpha_j)$ and $e_w=e(w/v)$.
Let $g_i=\gcd(k,m_i)$, $a_i=1-g_i/k$, and
$c_{ij}=1$ for equal multiplicities, $a_i$ otherwise.
\begin{lemma}[Unconditional]\label{local}
For a root distinct from the marks,
\[
 e_w-1+\ind_{t_w>0}
 \le t_w/L_m+\sum_{j\ne i}c_{ij}I_w(\alpha,\alpha_j)
 \le t_w/L_m+J_w .
\]
\end{lemma}
\begin{proof}
Send a mark avoiding all reduced roots to infinity by an integral
invertible coordinate change over $B_v$. Such a mark exists since
$q>n$. All roots are now integral. The valuation of the derivative
of the monic squarefree part at $\alpha$ is $J_w$, an integer.
The local minimal polynomial divides that part, and its derivative
generates a subideal of the different (by trace duality for the power
basis). Thus $J_w\ge e_w-1$.

First give every collision weight one. Only $t_w>0$ and $J_w=e_w-1$
need proof. Each local conjugate contacts the same mark to order $t_w$,
so $e_w-1\ge([E_w:B_v]-1)t_w$. Hence $[E_w:B_v]=e_w$ and no other
root outside the orbit reduces to this mark. The ratio of its evaluation
to the infinity evaluation is nonzero and a $k$th power in $B$.
Its order is $me_wt_w$, divisible by $ke_w$. Therefore $L_m\mid t_w$.
In fact $e_w>1$ would force $t_w=1$, so this case has $e_w=1$.

The sum $J_=$ over other roots of the same multiplicity is itself an
integer at least $e_w-1$ by the derivative argument for that factor.
The complementary sum $J_{\ne}$ is an integer too. If it vanishes
the preceding proof applies. If positive and $t_w>0$, then
$(1-a_i)t_w+a_iJ_{\ne}\ge1$. For $t_w=0$ use $J_=$ alone.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{marked}]
Outside $S$ ramification is tame. The excluded contribution to
$\delta_E-\delta_B$ is bounded by
$\sum_{\ell}(1+\floor{\log_\ell n})\log\ell$ over the underlying
rational primes, since the different exponent is at most
$e_w-1+v_w(e_w)$. This follows by differentiating an Eisenstein
equation over the maximal unramified subextension, whose nonzero
derivative terms have distinct orders modulo $e_w$.
Sum Lemma~\ref{local} with weights $\lambda_w$, averaging above each
$w$ in a splitting field for \eqref{contact}. The grouped collision
sums are invariant under prolongation. With unit weights and a
maximum-height root this gives
\[
 \delta_E+N^{(1)}_{E,S}\le
 (2(d-1)n/k+q/L_m+2(s-1))H+O(1).
\]
Comparison with \eqref{line} proves the type-specific bound by choosing
$\epsilon$ below its strict margin. A maximizing root that is a mark
already has bounded height.

For all types choose $i$ maximizing $H^*=a_i h_i$. If the chosen root
is a mark we are done since $a_j\ge1/2$. Otherwise retain the weights
and use \eqref{ht} before maximizing. Then
\begin{align*}
 (qa_i-\epsilon)h_i
 &\le 2h_i+\sum_{j\ne i}c_{ij}(h_i+h_j)
           +\frac{2(d-1)}k\sum_j m_jh_j+O(1)\\
 &\le 2H^*\sum_j\frac{k+(d-1)m_j}{k-g_j}+O(1)
 \le 2n\Psi_k(d)H^*+O(1).
\end{align*}
Indeed $c_{ij}(h_i+h_j)\le2H^*/a_j$, using $a_i+a_j\le2$ for
unequal multiplicities. Also
\[
 \frac{k+(d-1)m_j}{k-g_j}\le
 m_j\left(\frac1{g_j}+\frac d{k-g_j}\right)\le m_j\Psi_k(d)
\]
by $m_j\ge g_j$ and convexity on $[1,k/p]$. Taking
$2\epsilon<q-2n\Psi_k(d)$ bounds $H^*$ and hence $H\le2H^*$.

For a root of degree $b$ and height at most $H_0$, its primitive
minimal polynomial has coefficients bounded by $2^b\exp(bH_0)$ by
the Mahler measure formula. Enumerate these polynomials through degree
$dn$ or $n[K:\Q]$, include infinity, and form products of the linear
factors. Divide the evaluations by a nonzero one and try all choices
of $k$th roots of the ratios, testing the degree of the generated field
or membership in $K$. This also handles zero values. Heights can be
compared after exponentiating a common integral multiple, which gives
real algebraic numbers.

It remains to derive \eqref{line} from the three-mark input alone.
For $x\ne0,1$ of bounded absolute degree in $E$, that input asserts
\[
 h(x)\le(1+\eta)(\delta_E+N_E^{(1)}(\{0,1,\infty\},x))+O(1)
\]
effectively for positive rational $\eta$. Construct $\phi\in\Q(T)$
mapping the marks into the triple and branched only over it as follows. Start with the marks,
their conjugates and infinity, carrying forward images and new critical
values. If there are $r$ irrational finite points, apply the monic
polynomial with those simple roots. At most $r-1$ irrational critical
values remain. Once rational, place two endpoints and an intermediate
finite point at $0,1,a/(a+b)$ by an affine change, $a,b>0$ integers.
A multiple of $T^a(1-T)^b$ sending the middle point to 1 identifies
the endpoints without adding new critical values. Repeat and finish
by an affine map when at most two finite points remain.

For $e=\deg\phi$ the reduced inverse image of the triple has $e+2$
points by Riemann--Hurwitz. Outside bad reduction the extra contacts
cost at most $(e+2-q)h(\alpha)+O(1)$ by the product formula applied
to the reduced binary form of the extra divisor over the base.
Excluded primes cost a bounded amount by truncation. Homogeneous
B\'ezout identities give $h(\phi(\alpha))\ge e h(\alpha)-O(1)$.
Apply the input to $\phi(\alpha)$, divide by $1+\eta$ and subtract
the extra contacts. The coefficient remaining is
$q-2-e\eta/(1+\eta)$, as required for small $\eta$. The finite
inverse image itself is bounded separately.
\end{proof}

\subsection{Consecutive windows}
\begin{theorem}[Conditional on EV]\label{window}
For given $k,d$ there is a computable length $M_k(d)$ such that
$\Delta^k x_i^k=k!$ on a block of at least this length in a number
field of degree at most $d$ forces $x_i^k=(i+u)^k$ for some $u\in K$.
There is also a computable length independent of the leading
coefficient forcing every polynomial of degree at most $k$ taking
$k$th powers throughout the block to be $(a+bT)^k$.
\end{theorem}
\begin{proof}
Index from zero and set $\Delta z_i=z_{i+1}-z_i$. Interpolation at
the first $k+1$ positions and the recurrence give a monic polynomial
of degree $k$ in the first assertion. Add infinity, where its
homogenization has value 1, to $m=m_k(d)$ consecutive marks.
Theorem~\ref{marked} lists the non-power monic exceptions $\mathcal F$.
If $f$ is an exception on $N$ inputs, its $N-m+1$ translates
$f(T+j)$ are distinct by the coefficient of $T^{k-1}$ and all belong
to $\mathcal F$. Hence $m+\#\mathcal F$ suffices. The same coefficient
puts the centre of a monic power in $K$.

For the second assertion use $m+1$ finite marks and degree-$k$
homogenization, allowing roots at infinity. Distinct translates of
a nonconstant polynomial are projectively distinct by the leading and next coefficients. Apply
the same count to the projective list. A unique linear factor is
defined projectively over $K$, and one nonzero evaluation makes the
remaining scalar a $k$th power. Constants, including zero, are immediate.
\end{proof}

For fixed $K$ the monic finite-exception counts $m_k(1)$ are $8,9$
for $k=2,3$ and $2k+2$ for $k\ge4$. Indeed
$2k\Psi_k(1)=2k^2/(k-1)$ since $x^2/(x-1)$ increases on $[2,\infty)$.
In varying degree $m_2(d)=4d+4$.
For $\Delta^2 x_i^2=2c$ a long block therefore has $x_i^2=(a+bi)^2$
and $b^2=c$. When $c=0$ the values are constant. If $x_i\in R$
then $a=\pm x_0$ and $a+b=\pm x_1$ put $a,b$ in $R$.

\begin{remark}
In versions 2 and 3 of Xiao \cite{Xiao} the sign in the eighth row
of (7.6) disagrees with (7.1) (there is also a $\beta_1,\beta_3$
interchange at (6.41)--(7.1)). With the sign of (7.1) the matrix
can drop from rank five to four on the bilinear locus. This affects
the bilinear projection argument for Proposition~7.4 in those versions
and gives no counterexample to the proposition. In a
\href{https://mathoverflow.net/a/503496}{MathOverflow answer}
(November 2025), Xiao reports that the submitted revision includes
an appendix giving Adam Logan's alternative scheme-theoretic proof
of Proposition~7.4. We have not examined that appendix.
\end{remark}

\section{Optimal logarithmic square tests and lower bounds}\label{tests}
\subsection{Lower bounds}
\begin{theorem}[Unconditional]\label{kthree}
At any five distinct rational inputs infinitely many monic rational
nonsquare quadratics take square values. In particular
$s_2(d)\ge6+\floor{\log_2 d}$.
\end{theorem}
\begin{proof}
On the K3 surface $X_5$ forget two finite coordinates. The resulting
finite map to a smooth quadric in $\PP^3$ has no indeterminacy, since
the retained evaluations determine the quadratic. A rational sign
line splits the quadric. Choose the ruling projection for which this
line is a section. Its four lifts, obtained by choosing the signs of
the two omitted linear evaluations, give four rational sections of
$X_5\to\PP^1$. Two differing in just one sign meet where that
evaluation vanishes.

The general fibre is smooth by generic smoothness and geometrically
connected by Stein factorization, since the integral finite factor has
a section. Its self-intersection is zero, so adjunction gives genus
one. The K3 surface is relatively minimal. Choose one meeting section
as origin. The other has infinite order, since in the formal group at
the origin multiplication by $n\ne0$ has unit linear coefficient $n$
in residue characteristic zero, excluding nonzero torsion specializing
to zero. See \cite[Remark 7.6]{SS}. Thus multiples give infinitely
many distinct rational sections. Their rational points are Zariski
dense. Removing the sign lines and boundary leaves a dense set, whose
finite projection to the coefficient plane gives infinitely many
exceptions. This extends the elliptic pencil construction for
consecutive marks discussed by Lipman \cite{Lipman}.

Each additional test costs at most one square root per polynomial.
Thus $r\ge5$ probes still admit infinitely many exceptions in the union
whenever $2^{r-5}\le d$. Smaller sets can be enlarged to five.
\end{proof}

\begin{prop}[Unconditional]\label{seven}
Infinitely many rational monic nonsquares pass six consecutive tests.
There is a fixed set of seven distinct rational inputs with the same
property.
\end{prop}
\begin{proof}
On the symmetric sextuple write the roots as
$(x_0,x_1,x_2,x_2,x_1,x_0)$. Put $t=x_1+x_2$, $Y=2tx_0$.
Then $x_1-x_2=2/t$ and $Y^2=t^4+20t^2+4$.
The substitution $X=2(Y+t^2+10)$, $Z=2Xt$ gives
\[
 Z^2=X(X-16)(X-24),\qquad t=Z/(2X).
\]
The sextuple $(241,209,191,191,209,241)/60$ gives $P=(216,2880)$.
The double has $X=58081/900$. On the integral short model given by
$x=9X-120,\ y=27Z$ its abscissa is $46081/100$, so Nagell--Lutz
proves infinite order. The nonconstant function $c=4x_2^2-1$
therefore gives infinitely many rational parameters with $j^2+c$
square for $j=1,3,5$, and $(T-5/2)^2+c/4$ passes six tests.

Take $c_0=35581/900$ and
$(v_1,v_3,v_5)=(30/191,90/209,150/241)$, so
$v_j^2=j^2/(j^2+c_0)$. The quadratic
$g_c(t)=c/c_0+(1-c/c_0)t^2$ has square values at $\pm1,\pm v_j$,
namely 1 and $(j^2+c)/(j^2+c_0)$. Send 1 to infinity. Then
\[
 F_c(x)=x^2g_c(1+1/x)=x^2+2(1-c/c_0)x+1-c/c_0
\]
is nonsquare for $c\ne0,c_0$ and passes at
\[
 -\frac12,\quad-\frac{191}{161},\quad-\frac{191}{221},\quad
 -\frac{209}{119},\quad-\frac{209}{299},\quad
 -\frac{241}{91},\quad-\frac{241}{391}.
\]
The multiples $2P,\ldots,25P$ give 24 distinct examples with all
168 values nonzero, as checked by exact rational arithmetic.
Clearing the input denominators by $F(T)\mapsto B^2F(T/B)$ gives
integer tests as well.
\end{proof}

Each further symmetric pair costs at most one square root. Thus in
degree at most $d$ even $6+2\floor{\log_2 d}$ consecutive arguments,
or $7+2\floor{\log_2 d}$ suitably paired arguments, can have infinitely
many exceptions in the union. The displayed sextuple extends at both
ends by $\sqrt{79681}/60$ in $\Q(\sqrt{79681})$, giving eight
nontrivial consecutive values. Over $\Z$ the roots $6,23,32,39$
give differences of squares $493,495,497$.

Consecutive rigidity costs more. On $1-L,\ldots,L$ with $L\ge2$,
$T(T-1)$ takes squares after adjoining $\sqrt\ell$ for primes
$\ell\le L$. More generally $(T^{p-1}(T-1))^{k/p}$ passes after
adjoining their $p$th roots. The inner values are nonnegative for
$p=2$, and odd $p$ allows either sign. Thus $M_k(d)>2L$ whenever
$p^{\pi(L)}\le d$, giving a lower bound of order
$\log d\log\log d$ for fixed $k$ by the prime number theorem.

\subsection{Removing a finite list}
\begin{lemma}[Unconditional]\label{extra}
Given finitely many pairs $(f,B)$ of number fields and monic
degree-$k$ polynomials over them which are not translated powers,
one can compute an arbitrarily large positive integer $t$ such that
$f(t)\in K^k$ for $K/B$ finite implies $[K:B]\ge p$ for each pair.
\end{lemma}
\begin{proof}
For each pair choose a root of multiplicity $m<k$ and a separate
rational prime $\ell$ splitting completely in a Galois field containing
all roots and coefficients. Avoid denominators and collisions.
Such primes exist by Chebotarev and can be found by enumeration.
In the chosen completion $\Q_\ell$ impose contact of order exactly
one with the root by a class modulo $\ell^2$. Combine the classes by
the Chinese remainder theorem. Then $f(t)$ has valuation $m$ at the
selected prime of $B$, so any extension as stated has ramification
index divisible by $k/\gcd(k,m)\ge p$ there.
\end{proof}

\begin{theorem}[Conditional on EV]\label{sparse}
Over fixed $K$, one additional computable integer turns any $m_k(1)$
distinct integer arguments into a test set. For squares, seven
consecutive arguments and one additional computable integer suffice.
In degree at most $d$ a common set of $m_k(d)+1$ nonnegative integers
containing $0,\ldots,k$ is computable.
\end{theorem}
\begin{proof}
For fixed $K$ apply Lemma~\ref{extra} with $B=K$ to the list from
Theorem~\ref{marked}. This gives nine tests for squares. To obtain
eight, apply \eqref{evineq} to the consecutive $X_7/K$ with $r=1$,
empty boundary, $\epsilon=1/2$, canonical height $2h$, ample height
$h$ and $C<-\delta_K$. Every rational point lies in the computed
proper closed set. Decompose it geometrically and discard the lines.
Theorem A gives genus at least two on the normalization of each
remaining curve. Include all isolated points, singular points and
intersections of conjugate components separately. A $K$-point outside
these lies on a component defined over $K$ and lifts to its normalization
over $K$. There use the base-point-free canonical system for both
heights and the same negative constant. Its nonnegative height
forces all $K$-points into a computable zero-dimensional set.
Factoring and testing rationality gives the exact affine exception
list, so Lemma~\ref{extra} applies. This also gives the sufficient
consecutive length seven plus the number of exceptional polynomials.
Proposition~\ref{seven} makes seven sharp for consecutive finiteness.

For varying degree induct from $s=\floor{d/p}$. When $s>0$ include
the already constructed tests at $s$, then fill to $m_k(d)$ distinct
arguments, possible since $m_k(d)\ge m_k(s)+1$. For $s=0$ begin
with consecutive arguments. For each listed exception include every
field $B$ generated by its coefficients and a choice of roots of
the tested values with $[B:\Q]\le d$. All have degree greater than
$s$. Passing the extra test would force $[K:\Q]\ge p[B:\Q]>d$.
If the list is empty any fresh argument works.
\end{proof}

\subsection{Interpolation off the lines}
Write $X(q)$ for the surface with $q$ projective marks. For a
projective scheme $V$, let $H_V(j)$ denote its homogeneous coordinate
ring dimension in degree $j$.

\begin{lemma}[Unconditional]\label{curve}
An integral curve of degree $e$ off the sign lines of $X(q)$ satisfies
\[
 (q/2-4)H\le l(2g-2),\qquad H\ge le ,
\]
with the ordered-root notation of Section~\ref{geom}. In particular
for $q\ge9$ the sign lines exhaust curves of genus at most one.
\end{lemma}
\begin{proof}
Summing \eqref{localgeom} and using both Riemann--Hurwitz formulas
gives the first inequality for $l=2$, and the split calculation gave
the stronger coefficient $q/2-3$ for $l=1$. A coefficient hyperplane
pulls back to twice the hyperplane class. Multiplication of the two
linear factors has bidegree $(1,1)$, so $\deg\alpha+\deg\beta=2le$.
\end{proof}

\begin{theorem}[Conditional on EV]\label{log}
Put $\ell=1+\floor{\log_2 d}$, $t=\ell+\ceil{\ell/3}$,
$D=\min(d-1,6t-5)$ and $m=8+4D$. Any $m$ distinct rational arguments
give an effectively finite union of monic quadratic exceptions in
degree at most $d$. One can compute $m+1$ nonnegative integer tests
including $0,1,2$ with no exceptions. Thus
\[
 s_2(d)\le\min(4d+5,32\ell+5),\qquad s_2(d)=\Theta(\log(d+1)).
\]
\end{theorem}
\begin{proof}
We improve the degree in Lemma~\ref{disc}. A nonzero coordinate and
at most $\ell-1$ further coordinates generate the whole ratio field,
since each strict adjunction at least doubles the degree. When the
second bound for $D$ is used, $m+1=24t-11\ge4t$. Retain $4t$
coordinates including the generators.
Projection cannot increase height and preserves the nonsquare condition
since any three squared coordinates determine the form. It suffices
to interpolate any reduced set $Z$ of at most $d$ points off the lines
of $X=X(4t)$ in degree $6t-5$.

\smallskip\noindent\emph{A graded calculation.}
Suppose a graded quotient $A$ of $\C[x_1,\ldots,x_a,z]$ has relations
$x_i^2-c_i^2z^2$ and a degree-$r$ form $G$ nonzero at every
$(\pm c_1,\ldots,\pm c_a,1)$. If $A_{r-1+b}\ne0$ for $b\ge0$,
its Hilbert series dominates coefficientwise
\begin{equation}\label{graded}
 (1+T)^b(1+T+\cdots+T^{r-1}).
\end{equation}
For $b=0$ use generation in degree one. For $a=0$ no $b>0$ is
possible. Induct on $a$, taking the factors $L,L'$ of the last
quadric and writing $j=r-1+b$. If one kills $A_{j-1}$, quotient
by it and keep $b$. Otherwise $A/(L)$ is nonzero in degree $j-1$
because $L'$ acts nontrivially there and kills $L A_{j-2}$.
Also $A/(0:L)$ is nonzero there since $L$ acts nontrivially.
These quotients eliminate one variable by $L$ and $L'$ respectively,
even for repeated factors. Multiplication by $L$ gives the exact
sequence adding their Hilbert series with a shift of one for the
second. Induction with $b-1$ gives \eqref{graded}.

\smallskip\noindent\emph{Excluding curves in the base.}
Set $r=1+\ceil{\ell/3}$, so $t=r-1+\ell$. The coordinate ring of
$X$ is free over any three coordinates, with squarefree basis in
the others by the monic square relations. Hence
\[
 H_X(r)=\sum_{j=0}^r\binom{4t-3}{j}\binom{r-j+2}2>d .
\]
For $\ell\ge5$, $4t-3\ge8r$ and the last binomial contribution
is at least $8^r\ge2^\ell$. For $\ell=1,2,3,4$ direct substitution
suffices. Choose $G$ of degree $r$ through $Z$ nonzero on $X$.

Suppose an integral curve $C$ off the lines persists in the common
base of the degree-$t$ forms through $Z$. Then $H_C(t)\le d$ and
$C\subset V(G)$ by taking multiples. Project finitely to the plane
of the three chosen coordinates. Choose two linear forms $L_1,L_2$
there cutting out a point outside the image of $X\cap V(G)$, with
$L_1$ nonzero on $C$. Let $\Omega=C\cap V(L_1)$ have length
$e=\deg C$. Reduce its saturated coordinate ring modulo $L_2$,
a nonzerodivisor since it avoids the support. The quotient $A$ has
Hilbert function $H_\Omega(j)-H_\Omega(j-1)$ with $H_\Omega(-1)=0$.
The three coordinates now are multiples of $z$, so \eqref{graded}
applies, since $G$ misses the whole fibre. If $A_t\ne0$, summing
\eqref{graded} gives $H_\Omega(t)\ge r2^\ell>d$, impossible since
$H_\Omega(t)\le H_C(t)$. Thus $A_t=0$ and $H_\Omega(j)=e$ for
$j\ge t-1$.

The quotient of the coordinate ring of $C$ by $L_1$ surjects onto
the saturated ring of $\Omega$. Hence $H_C(j)-H_C(j-1)\ge H_\Omega(j)$.
Summing and using the Hilbert polynomial $ej+1-p_a(C)$ gives
\begin{equation}\label{genus}
 g(C)\le p_a(C)\le\sum_{j\ge1}(e-H_\Omega(j))\le(t-2)e .
\end{equation}
But Lemma~\ref{curve} gives $2g(C)-2\ge(2t-4)e$, a contradiction.

\smallskip\noindent\emph{Interpolation with possible fixed lines.}
The base scheme $W$ on $X$ has dimension at most one, and the points
of $Z$ are isolated in it. Write $H_X$ here for the hyperplane class
and $M=K_X+(2t+1)H_X=(6t-5)H_X$. The ideal $\mathcal I$ generated
by the degree-$t$ system satisfies $H^1(\mathcal I(M))=0$.
Indeed in its twisted Koszul complex the first term mapping onto
$\mathcal I(M)$ has vanishing $H^1$ by Kodaira. The image of the
second has vanishing $H^2$ as a quotient of copies of
$\OO_X(K_X+H_X)$ on a surface. The remaining homology is supported
on $W$ and has no $H^2$, proving the assertion. Thus sections
restrict onto $W$, hence onto the isolated reduced points $Z$,
whose local schemes are open and closed summands. Projective normality
of the complete intersection lifts these sections to ambient forms.

\smallskip\noindent\emph{The discriminant coefficient.}
Lemma~\ref{disc} now gives $\delta_B\le2Dh(Y)+\log d$.
For quadratics $h(Y)\le H+O(1)$ in \eqref{ht}. The type-specific
proof of Theorem~\ref{marked} applies with $q=m+1>8+4D$.
Only the discriminant coefficient changes. The root degree bound
remains $2d$, and the search still uses degree $d$ for the witness
field. Both entries defining $D$ increase strictly from
$\floor{d/2}$ to $d$ for $d\ge2$, so the induction of
Theorem~\ref{sparse} adds one test. Finally $6t-5\le8\ell-1$.
The lower bound is Theorem~\ref{kthree}.
\end{proof}

\subsection{Higher exponents}
\begin{theorem}[Conditional on EV + EGH]\label{higher}
For fixed $k\ge2$, $s_k(d)=\Theta_k(\log(d+1))$. Integer test sets
of this order are computable. Any prescribed rational arguments of
this cardinality with sufficiently large computable implied constant
give effective finiteness of the union of exceptions.
\end{theorem}
\begin{proof}
At $m$ arguments $T^k+c$, $0\ne c\in\Q$, passes after adjoining $m$
roots, at cost at most $k^m$ in degree. Varying $c$ proves the lower
bound even for finiteness.

Let $V_k(q)$ denote the inverse image of the degree-$k$ evaluation
space under coordinatewise $k$th powers on $\PP^{q-1}$. The same
minor argument as in Section~\ref{geom} gives a smooth integral
complete intersection of $q-k-1$ equations of degree $k$, of dimension
$k$. The pure linear powers lift to lines by independent choices of
roots of unity. For any other integral curve of degree $e$,
\begin{equation}\label{highgen}
 2g-2\ge(q-2k^2/(k-1))e/2\qquad(q\ge2k^2/(k-1)).
\end{equation}
Indeed take $h_i$ to be the degree of a root function divided by the
degree of its defining cover of the normalization. Multiplication of
the factors gives $\sum m_i h_i=ke$. Choose a nonconstant root
maximizing $H^*=a_i h_i$. On its own root cover of degree $l$,
Riemann--Hurwitz for the root function and for the cover gives
$(q-2)lh_i\le l(2g-2)+\sum_w(e_w-1+\ind_{t_w>0})$.
Lemma~\ref{local} works unchanged in residue characteristic zero.
After division by $l$, the contact sum with the marks is $qh_i$,
and the normalized diagonal intersections are $h_i+h_j$ by pullback
to a splitting cover. The weighted estimate of Theorem~\ref{marked}
with $d=1$ therefore gives $(q-2k\Psi_k(1))H^*\le2g-2$.
Use $H^*\ge e/2$ and $\Psi_k(1)=k/(k-1)$.

Set
\begin{align*}
 h&=1+\floor{\log_2 d},\qquad r_0=\max(2,h),\\
 r_{j+1}&=k(r_j-1)+(k-1)h+1\quad(0\le j\le k-2),\\
 t&=r_{k-1},\qquad q_0=4t+4k+4,\\
 D_0&=(k-1)q_0-k(k+1)+kt+1,\qquad D=\min(d-1,D_0).
\end{align*}
On $X=V_k(q_0)$ let $W_j$ be the base of the degree-$r_j$ system
through at most $d$ reduced points $Z$ off the lines. These bases
are nested. The coordinate ring is free over $k+1$ coordinates with
exponents below $k$ in the rest. Squarefree monomials in $h$ remaining
coordinates padded by one chosen coordinate to degree $r_0$ give
$2^h>d$ independent forms. Hence $\dim W_0\le k-1$.

Suppose $\dim W_j=b\ge1$ and a $b$-dimensional component off the
lines persists in $W_{j+1}$. Take $k-b$ general forms of the defining
system of $W_j$ cutting $X$ to dimension $b$, avoiding at each step
all components of greater dimension. Cut the persistent component by
$b-1$ general hyperplanes to get an integral curve $C$ by Bertini.
Then $H_C(r_{j+1})\le d$. Take one more general section $\Omega$
and reduce its saturated coordinate ring by a further general linear
form as above. In the remaining $q_0-b-1$ variables the ideal contains
a regular sequence of $q_0-k-1$ forms of degree $k$ and $k-b$ of
degree $r_j$. Indeed the $b+1$ hyperplanes miss the complete
intersection of dimension $b$, so these forms are a homogeneous
system of parameters in a polynomial ring.

By \cite[Corollary 1.2]{EGH}, an Artinian homogeneous
quotient containing a full regular sequence of degrees $a_i\ge2$
has the Hilbert function of a monomial quotient containing the powers
$x_i^{a_i}$ in its defining ideal. A surviving monomial of degree
$r_{j+1}$ has degree at most $(k-b)(r_j-1)$ in the last group,
so uses at least $h$ distinct variables of the first group.
Its squarefree divisors give $2^h>d$ surviving monomials in degrees
through $r_{j+1}$, contradicting $H_\Omega(r_{j+1})\le d$.
Thus \eqref{genus} gives $g(C)\le(r_{j+1}-2)e$, impossible by
\eqref{highgen} and the choice of $q_0$. The dimension drops until
at most one remains, and the next step removes all curves off the
lines. Hence $Z$ is isolated in $W_{k-1}$.

By adjunction $M=K_X+(kt+1)H=D_0H$ for the hyperplane class $H$.
In the twisted Koszul complex of the last system let $B_0=\mathcal I(M)$
and $B_i,Z_i$ be the image into and kernel out of term $i$.
For $1\le i\le k$ that term has vanishing $H^i$ by Kodaira, and
$Z_i/B_i$ has support of dimension at most one. Descending from
$i=k$, $H^{i+1}(Z_i)$ vanishes by dimension or as a quotient of
$H^{i+1}(B_i)$, whence $H^i(B_{i-1})=0$. This gives interpolation
as in Theorem~\ref{log}.

Use $m_k(1+D)$ finite arguments and infinity. When $D=D_0$ there
are enough coordinates to retain $q_0$ including field generators
since $D_0\ge q_0$. Lemma~\ref{disc} allows $1+D$ in place of $d$
only in the discriminant coefficient of Theorem~\ref{marked}.
The count increases strictly from $\floor{d/p}$ to $d$ whenever
the former is positive, by the recurrence and the slopes in $m_k$.
Theorem~\ref{sparse}'s induction adds one test. All counts are
$O_k(h)$.
\end{proof}

\section{Diagonal quadratics and a single four-variable relation}\label{logic}
Let $\Z\subseteq R\subseteq K$ with $K$ a number field. Write
$\Hten(R)$ for solvability of integer-coefficient polynomial equations
over $R$, and $\mathrm D_k(R)$ for solvability of finite systems
\begin{equation}\label{diagonal}
 \sum_j a_{ij}X_j^k=b_i,\qquad a_{ij},b_i\in\Z .
\end{equation}
Finite polynomial systems reduce to one equation by combining two
at a time as $f^2-Dg^2=0$ with a fixed rational prime $D$ unramified
in $K$, hence nonsquare there. All reductions below are many-one.
By \jr\ we assume that for each $K$ some
$P\in\Z[X,\mathbf Y]$ satisfies
\[
 x\in\Z\quad\Longleftrightarrow\quad
 \exists\mathbf y\in K^s\quad P(x,\mathbf y)=0\qquad(x\in K).
\]
We do not assume an algorithm producing $P$ from $K$. We first give
the translations that do not need this definition.

\subsection{A block for a ring element}
\begin{theorem}[Conditional on EV]\label{block}
From a degree bound for $K$ one can compute a reduction
$\Hten(R)\le_m\mathrm D_2(R)$ valid simultaneously over every such
$R$. Multiplication is positive existentially definable by conjunctions
in $(R;0,1,+,\mathrm{Sq})$, with $\mathrm{Sq}$ the unary square predicate.
\end{theorem}
\begin{proof}
Take a nonnegative integer test set $A$ containing 0 and 1.
For free elements $u,v$ the conjunction
$\bigwedge_{a\in A}\mathrm{Sq}(v+2au+a^2)$ says $v=u^2$ by
coefficient comparison. Polarization then defines multiplication by
addition and three square graphs. A literal graph cannot be a
projection of pure diagonal rows, which allow independent changes of
sign. Instead represent each element by variables $X_a$ satisfying
\[
 X_a^2-(1-a)X_0^2-aX_1^2=a(a-1)\quad(a\in A\setminus\{0,1\}).
\]
Putting $P_u=X_1^2-X_0^2-1$, $Q_u=X_0^2$, these rows give
$X_a^2=a^2+aP_u+Q_u$. The tests force $P_u=2u$, $Q_u=u^2$ for a
unique $u$ in the field. Since $u=\pm X_0$ it belongs to $R$.
Conversely set $X_a=u+a$.

Use a separate block for each wire of an arithmetic circuit, including
outputs constrained to zero. The additional rows are
\[
\begin{array}{c|l}
 u=c & P_u=2c\\
 u=v & P_u=P_v\\
 u=v+w & P_u=P_v+P_w\\
 u=vw & P_z=P_v+P_w,\qquad P_u=Q_z-Q_v-Q_w
\end{array}
\]
with a fresh block $z$ for each product. Expand and move constants
to the right to obtain \eqref{diagonal}. The product row says
$2u=(v+w)^2-v^2-w^2$. Only cancellation of 2 in a domain is used.
\end{proof}

\subsection{One matrix for each ambient field}
\begin{theorem}[Conditional on EV + JR]\label{matrix}
Fix $K$ and a nonrecursive recursively enumerable set $W\subset\mathbb N$.
There is one integer matrix $A$ and an integer vector $b(N)$ with just
one entry varying affinely in $N$ such that
\[
 \begin{aligned}
 N\in W&\ \Longrightarrow\ A(X_j^2)_j=b(N)\text{ has an integer solution},\\
 N\notin W&\ \Longrightarrow\ A(X_j^2)_j=b(N)\text{ has no solution in }K .
 \end{aligned}
\]
Thus $\mathrm D_2(R)$ and the positive existential theory with the
square predicate are undecidable for every intermediate $R$.
\end{theorem}
\begin{proof}
We first replace field witnesses for the integer definition by witnesses
that can be chosen integral on integer inputs. Choose distinct odd
primes $p_1,p_2$ unramified in $K$ with $p_1\equiv1\bmod8$ and
$p_2\equiv1\bmod p_1$, by Dirichlet. Put
\[
 Q(t)=(t^2-p_1)(t^2-p_2)(t^2-p_1p_2).
\]
Each radicand has odd valuation somewhere in $K$. Yet $Q$ has a root
modulo every positive integer. At 2 use $p_1\equiv1\bmod8$, at
$p_1$ use $p_2$, and at $p_2$ use $p_1$ by quadratic reciprocity.
At another odd prime one of the three unit squareclasses is trivial.
Hensel lifting and the Chinese remainder theorem suffice.

For a rational basis $\omega_j$ of $K$, expand symbolically
\[
 P\left(X,\left(\sum_j A_{ij}\omega_j\right)_i\right)
     =\sum_j\omega_j P_j(X,\mathbf A),\qquad P_j\in\Q[X,\mathbf A].
\]
Substitute $\mathbf A=\mathbf U/Q(t)$ and clear denominators in all
$P_j=0$. For integer $x$ the coordinates of a field witness are
rational, so choose integer $t$ making $Q(t)$ divisible by their
common denominator and take $\mathbf U$ integral. Conversely any
$K$-solution has $Q(t)\ne0$ and implies $P=0$ by the symbolic identity.
This implication needs no independence of the basis over $K$.

Use a fixed Davis--Putnam--Robinson--Matiyasevich system for $W$
over the integers \cite{DPRM}, with four squares for nonnegativity
if needed. Impose the modified integer definition on its integer
variables. Fix the input wire by $u=N$. Every yes instance now lifts
over $\Z$ and a $K$-solution forces membership in $W$. Apply
Theorem~\ref{block} for $K$. Integer wire values have integer lifts,
and the only varying row is $X_1^2-X_0^2=2N+1$ in the input block.
The same promise holds over every $R$ by inclusion. Finally a diagonal
system is a conjunction of additive equations in elements constrained
to be squares.
\end{proof}

The dependence on the ambient field is essential for general
same-ring translations. A diagonal quadratic system soluble in some
number field gives a consistent rational linear system on replacing
squares by independent variables. A rational solution of that system
lifts over a multiquadratic extension. Such an extension cannot contain
a root of $T^3-2$, so no single diagonal instance can preserve that
polynomial's solvability over all number fields.

\subsection{One relation}
Write $\mathcal B(A,B,C,D)$ for $A^2+B^2-C^2-D^2=2$.
\begin{theorem}[Conditional on EV + JR]\label{single}
For fixed $K$, finite conjunctions of $\mathcal B$ are undecidable
simultaneously over every $\Z\subseteq R\subseteq K$. Each row can
have four distinct variable names, with no parameters, and each
variable at most three occurrences in the system. The instances may
be promised to have an integer solution or no $K$-solution.
\end{theorem}
\begin{proof}
Temporarily allow right sides 0 and 2 and repeated names.
Choose $h\ge40$ with $2h+1$ at least the consecutive threshold.
For each centre $U$ impose
$X_{j-1}^2+X_{j+1}^2-X_j^2-X_j^2=2$ inside $[-h,h]$.
Write $[U]_j$ for the single square $X_j^2$. Rigidity gives
$[U]_j=(U+j)^2$ with $U=\pm X_0\in R$ uniquely determined.

Equality $A^2=B^2$ is expressed by $\mathcal B(A,P,T,Q)$ and
$\mathcal B(B,P,T,Q)$ with three fresh names. Subtract to decode,
and lift by $P=A+2$, $T=Q=A+1$. Thus equating $[U]_{-c-1}$ and
$[U]_{-c+1}$ imposes $U=c$ for small constants. Build the remaining
integers by additions and reversed additions.

For $n=2,24,40,30$, the row
$[Z]_1+[U]_{-n}=[Z]_{-1}+[U]_n$ says $4Z=4nU$.
To impose $U=V+W$ set $Z=24U$, $C=40V$, $D=30W$ this way.
With one fresh variable $H$ impose
\[
 [Z]_{5r}+H^2=[C]_{3r}+[D]_{4r}\quad(r=1,3).
\]
Since $25=9+16$, subtraction gives $5Z=3C+4D$, hence the required
sum. Conversely $H=32V-18W$ works because
\[
 (24(V+W))^2+(32V-18W)^2=(40V)^2+(30W)^2 .
\]
For $U=VW$ introduce $S=V+W$, $V=T+W$ and impose
$[U]_1+[T]_0=[U]_{-1}+[S]_0$, or $4U=S^2-T^2$.
This already translates arbitrary circuits over $R$ with both right
sides.

Now represent each circuit value $x$ by $U=2x$. Constants 0 and 1
become 0 and 2, addition is unchanged, and a product uses $Z=2U$
and $Z=VW$. In the intended lift all centres and all $H$ are even
in $R$. In each homogeneous row $A^2+B^2=C^2+D^2$ as ordered above,
$A,C\in1+2R$ and $B,D\in2R$, by the shifts. Replace that row by
\[
 \mathcal B(A,P,D,Q),\qquad \mathcal B(C,P,B,Q).
\]
Subtraction recovers the homogeneous row for every solution. To lift,
write $2-A^2+D^2=1+4r'$ and set $P=1+2r'$, $Q=2r'$.
Every original solution lifts over $R$, and decoding by halving the
centres gives a solution in $\operatorname{Frac}R$.

Apply this to the polynomial systems before diagonalization in
Theorem~\ref{matrix}, building $N$ by binary doubling and addition.
The promise follows. Finally give every occurrence its own variable
and chain consecutive copies by the two-row equality of squares.
Each copy appears in its original row and at most two links, and
each auxiliary variable of a link appears twice. The rows have four
distinct names and equal squares suffice to reassemble any solution.
\end{proof}

\begin{cor}[Conditional on EV]\label{normal}
Given a degree bound $d$, the same restrictions on names and occurrences
allow direct translation of $\Hten(R)$ to the single relation over
the same $R$ if $1/2\in R$ or $R$ is integrally closed in its fraction
field. With right sides 0 and 2 the translation works for every $R$.
\end{cor}
\begin{proof}
Only halving needs attention. For normal $R$ add power gates through
$x^{d+1}$ for every original unknown before scaling. All these decoded
powers belong to $\tfrac12R$. The space $R/2R$ has dimension at most
$d$ over $\F_2$, since rational dependence of lifts gives a primitive
integer dependence nonzero modulo 2. Hence in $(\tfrac12R)/R$ a
nonempty sum of distinct powers vanishes. The resulting monic relation
makes $x$ integral over $R$, as required.
\end{proof}

\begin{ringprop}[Unconditional]\label{cubic}
There is a cyclic cubic field $K$ and a proper order $R$ such that
every conjunction of $\mathcal B$ has the same solvability over $R$
and $\OO_K$, whereas some integer polynomial distinguishes them.
\end{ringprop}
\begin{proof}
Take the cubic subfield of $\Q(\zeta_{31})$, with defining polynomial
$x^3+x^2-10x-8$. Its discriminant is $961$ and the generator has
index two, as verified in Section~\ref{cert}. Since 2 has order five
modulo 31 it belongs to the subgroup of order ten fixing $K$.
Thus 2 splits completely and $\OO_K/2\OO_K=\F_2^3$. Take the
inverse image $R$ of the subring with first two coordinates equal.

In each completion $\Q_2$ an integral square is 0 or 1 modulo four.
The two pair sums in a row must therefore be 2 and 0 in some order
modulo four. In each connected component of the incidence graph all
residue vectors are a fixed vector $v$ or its complement. Two entries
of $v$ agree. A single cyclic Galois permutation applied to the whole
component moves an agreeing pair into the first two slots for both
vectors. This gives a solution in $R$, and inclusion gives the converse.

For separation impose the multiplication table of an integral basis
of $\OO_K$ on its proposed images, including the expression for 1.
A solution in $R$ would give a unital map $\OO_K\to R$ extending to
a field automorphism of $K$. Every such automorphism maps $\OO_K$
onto itself, a contradiction. The actual basis solves the system in
$\OO_K$. A sum of squares combines it into one equation since $K$ is
totally real. The separating equation uses the full multiplication
table, avoiding any assumption of monogenicity.
\end{proof}

\subsection{A translation depending on the ring}
\begin{ringlemma}[Unconditional]\label{fixed}
Fix $R$, $F=\operatorname{Frac}R$, $d=[F:\Q]$ and an integer $L\ge1$.
Suppose a computable translation of polynomial systems lifts all
$R$-solutions, and any target solution over $R$ decodes to an
$F$-solution with each source variable in $L^{-1}R$. Then finite
data depending on $R$ suffice to obtain a many-one reduction from
$\Hten(R)$ to this target.
\end{ringlemma}
\begin{proof}
Set $M=L^d$. For each prime $\ell$, primitive integer dependence
as above gives $\#(R/\ell R)\le\ell^d$. Multiplication is injective
by nonzero integers, so iteration gives $\#(R/MR)\le M^d$.
Fix representatives $T\subset R$. For each $\sigma\in\operatorname{Aut}_{\Q}F$
with $\sigma(R)\not\subset L^{-1}R$ fix $b_\sigma\in R$ witnessing
failure. Choose a primitive element $\theta\in R$ by clearing rational
denominators, since the rational span of $R$ is a finite-dimensional
domain and hence $F$.

Before translation add variables for these constants. Impose the
minimal equation of $\theta$ and $n_cY_c=P_c(Y_\theta)$ for each
other constant, using $n_cc=P_c(\theta)$ with integer coefficients
and $n_c\ne0$. For each original $x$ add a fresh $y$ and impose
\[
 \prod_{c\in T}(x-Y_c-My)=0 .
\]
Every $R$-solution extends. Conversely a decoded root of the minimal
equation in $F$ determines one automorphism $\sigma$, so all
$Y_c=\sigma(c)$. The witnesses force $L\sigma(R)\subseteq R$.
For $j=\operatorname{ord}(\sigma)\le d$, iterate $j-1$ times and
apply $\sigma$ to obtain $L^{j-1}R\subseteq\sigma(R)$. Hence
$M(L^{-1}R)=L^{d-1}R\subseteq\sigma(R)$, and the product forces
$x\in\sigma(R)$. Apply $\sigma^{-1}$ to the original equations.
All choices are finite and can be fixed even when membership in $R$
is noncomputable.
\end{proof}

With $L=2$ this proves, under \ev, direct equivalence to $\Hten(R)$
for the restricted relation over each fixed $R$. Proposition~\ref{cubic}
shows why the finite choices cannot generally be made for the ambient
field alone.

\section{Higher-power diagonal systems over nonnormal subrings}
\subsection{Failure of descent}
For a primitive cube root $\omega$ set $\OO=\Z[\omega]$ and
$R=\Z+2\OO$. The cube roots of unity map onto $\F_4^\times$ modulo
$2\OO$. Multiplying any $z\in\OO$ by one of them puts it in $R$.
Thus $R^3=\OO^3$ as sets of cubes. In particular $(T+\omega)^3$
has values in $R^3$ at every integer although its centre is outside
$R$. No pure diagonal cubic system separates these rings, whereas
$X^2+X+1=0$ does.

With a unary $k$th-power predicate and free $x,y\in R$, under \ev\
one can still define $y=x^2$. Require for all $a$ in a test set that
\[
 a^k+kxa^{k-1}+\binom{k}{2}ya^{k-2}+\sum_{j=0}^{k-3}c_j a^j
 \in R^k
\]
for common existential coefficients $c_j\in R$. The binomial expansion
lifts and the two leading comparisons decode, with an empty sum for
$k=2$. Polarization defines multiplication.

\begin{lemma}[Unconditional]\label{span}
The additive span $S$ of $R^k$ is a unital subring containing $k!R$.
For degree at most $d$ it is the image of one integer linear combination
$W$ of powers in $R$, computable from $k,d$.
\end{lemma}
\begin{proof}
Products of powers are powers and $1=1^k$. Finite differences give
\[
 k!z=\sum_{i=0}^{k-1}(-1)^{k-1-i}\binom{k-1}i\big((z+i)^k-i^k\big).
\]
By the rank argument of Lemma~\ref{fixed}, $\#(R/k!R)\le(k!)^d$.
In $S/k!R$ a shortest sum of signed powers has no repeated partial
sums, so $(k!)^d$ pairs $u_i^k-v_i^k$ with zero padding suffice
modulo $k!R$. Add the displayed combination with independent power
variables in place of each power. Its image contains $k!R$ and stays
in $S$, proving the claim.
\end{proof}

\begin{ringtheorem}[Conditional on EV + JR]\label{powers}
For every fixed $k\ge2$ and every unital subring $R$ of a number
field, $\mathrm D_k(R)$ is undecidable. The same fixed-matrix promise
as in Theorem~\ref{matrix} holds with $k$th powers.
\end{ringtheorem}
\begin{proof}
Start with $\Hten(S)$, undecidable by Theorem~\ref{matrix} applied
to $S$ and the combination of polynomial equations. Represent a wire
by $u=W(\mathbf U)$ and interpolate
\[
 G(T)=\sum_{j=0}^k X_j^k\prod_{\substack{0\le i\le k\\i\ne j}}
 \frac{T-i}{j-i}.
\]
Take tests including $0,\ldots,k$ from Theorem~\ref{sparse}. Impose
monicity, $[T^{k-1}]G=kW(\mathbf U)$ and $G(a)=X_a^k$ at the
remaining tests. These are rational linear conditions on powers.
They force $G=(T+u)^k$, so $Q_u=[T^{k-2}]G/\binom{k}{2}=u^2$.
Every $u\in S$ lifts by its representation and $X_a=u+a$.
Use the circuit rows of Theorem~\ref{block} with $P_u=2W(\mathbf U)$
and clear fixed denominators. This translates $\Hten(S)$ to
$\mathrm D_k(R)$.

For the matrix promise instead use the polynomial systems in
Theorem~\ref{matrix} and omit $W$, reading $u=[T^{k-1}]G/k$.
Integer centres lift integrally, and field decoding suffices for
soundness. Only the input equality varies.
\end{proof}

Under \ev\ alone the latter interpolation gives a direct equivalence
with $\Hten(R)$ for each fixed $R$. Indeed
$k!u=\Delta^{k-1}(G-T^k)(0)\in R$, so Lemma~\ref{fixed} applies
with $L=k!$. For normal rings the centre already lies in the fraction
field and satisfies $u^k=X_0^k$, hence belongs to $R$. This gives a
degree-uniform translation there. The reverse directions follow by
combining polynomial equations.

\section{Reproducible computational certificates}\label{cert}
In the \href{https://github.com/jackryan225/buchi-diagonal-quadratics}{accompanying repository},
the command \texttt{./verify/run\_all.sh} runs five checks using Python 3
and PARI/GP.
The orbifold program enumerates \eqref{fibres} by exact fractions
and checks the index-four permutations. The interval program proves
the face signs, side and polygon inequalities and both trace
enclosures. The lattice program verifies the two quintic computations,
the transformed potential and the exact Gram determinant bounds.
Its separate numerical integration of monodromy and the numerical
triangle test in the orbifold program are consistency checks only.
The arithmetic programs check concrete examples, counting inequalities,
the cubic field and the matrix calculation in the remark of
Section~\ref{arithmetic}. These finite checks do not implement the
algorithm assumed in \ev.

\end{document}